\documentclass[paper=a4,english,fontsize=11pt,parskip=half,abstract=true]{scrartcl}
\usepackage{babel}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[left=20mm,right=20mm,top=30mm,bottom=30mm]{geometry}
\usepackage{amsmath}
\usepackage{amsthm}
\usepackage{amssymb}
\usepackage{thmtools}
\usepackage{mathtools}
\mathtoolsset{centercolon} 
\usepackage[bookmarks=true,
            pdftitle={The largest 4-general set in PG(4,7) has 20 points},
            pdfauthor={Benjamin Sambale},
            pdfkeywords={4-general set, finite projective space, linear code, minimum distance, computer search},
            pdfstartview={FitH}]{hyperref}

\newtheorem{Thm}{Theorem}
\newtheorem{Lem}[Thm]{Lemma}
\newtheorem{Cor}[Thm]{Corollary}
\addto\extrasenglish{}
\numberwithin{equation}{section}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\PG}{\operatorname{PG}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\wt}{\operatorname{wt}}

\title{The largest $4$-general set in $\PG(4,7)$ has $20$ points}
\author{Benjamin Sambale\footnote{Institut für Algebra, Zahlentheorie und Diskrete Mathematik, Leibniz Universität Hannover, Welfengarten 1, 30167 Hannover, Germany,
\href{mailto:sambale@math.uni-hannover.de}{sambale@math.uni-hannover.de}}}
\date{\today}

\begin{document}
\frenchspacing
\maketitle
\begin{abstract}\noindent
A set of points of $\PG(n,q)$ is called $4$-general if no four of its points lie on a plane. We show that the largest $4$-general set in $\PG(4,7)$ has $20$ points. In particular, there is no linear $[21,16,5]$ code over $\FF_7$. We also show that there is no linear $[21,5,15]$ code over $\FF_7$. The proof is a computer search, organized by the largest number of points of the set in a hyperplane.
\end{abstract}


\section{Introduction}

Let $\FF_q$ be the field with $q$ elements. The points of the projective space $\PG(n,q)$ are the one-dimensional subspaces of $\FF_q^{n+1}$. We say that a nonzero vector $v\in\FF_q^{n+1}$ \emph{represents} the point $\langle v\rangle$. A set $S$ of points of $\PG(n,q)$ is called \emph{$4$-general} if no four points of $S$ lie on a plane. If $|S|\ge 4$, this means that any four vectors representing distinct points of $S$ are linearly independent. Let $M_3(n,q)$ be the largest size of a $4$-general set in $\PG(n,q)$. For $n\ge 3$, a $4$-general set of this size is not contained in a hyperplane, since any point outside the hyperplane could be added. Pavese~\cite{Pavese} gave bounds for $M_3(n,q)$.

An $[n,k]_q$ code is a $k$-dimensional subspace of $\FF_q^n$, and an $[n,k,d]_q$ code is an $[n,k]_q$ code with minimum distance $d$. Lu, Yang, Fu and Song~\cite{LYFS} showed $M_3(4,4)=11$ and $M_3(4,5)=12$, using the following correspondence: if $H$ is an $(n+1)\times N$ matrix of rank $n+1$ over $\FF_q$ whose columns represent $N$ distinct points of $\PG(n,q)$, then these points form a $4$-general set if and only if $H$ is a parity check matrix of an $[N,N-n-1,d]_q$ code with $d\ge 5$. Indeed, a code has minimum distance at least $5$ if and only if any four columns of a parity check matrix are linearly independent~\cite[Theorem~10 of Chapter~1]{MacWilliamsSloane}. Van de Voorde and Voloch~\cite{VdVV} constructed $4$-general sets of size $2q+1$ in $\PG(4,q)$ whenever $3$ is not a square in $\FF_q$.

For $q=7$, the tables~\cite{Grassl} of Grassl list $4\le d_7(n,n-5)\le 5$ for $19\le n\le 30$, where $d_q(n,k)$ denotes the largest minimum distance of an $[n,k]_q$ code. Our main result settles these entries.

\begin{Thm}\label{main}
We have $M_3(4,7)=20$. Equivalently, there is a $[20,15,5]_7$ code, but there is no $[21,16,5]_7$ code. Moreover, there is no $[21,5,15]_7$ code.
\end{Thm}

A $4$-general set of $20$ points is given in \autoref{secex}. Together with the bounds of~\cite{Grassl}, \autoref{main} implies:

\begin{Cor}\label{cor}
We have $d_7(19,14)=d_7(20,15)=5$, $d_7(n,n-5)=4$ for $21\le n\le 30$ and $d_7(21,5)=14$.
\end{Cor}

The proof of \autoref{main} is computer assisted. Let $S$ be a $4$-general set of $21$ points in $\PG(4,7)$, and let $m$ be the largest number of points of $S$ in a hyperplane. In \autoref{secprelim} we show $6\le m\le 8$. The cases $m\in\{7,8\}$ are excluded in \autoref{secseven} by a search over cosets of an MDS code, and the case $m=6$ is excluded in \autoref{secsix} by a search over the points outside a hyperplane. The programs used in the proof of \autoref{main} and the logs of the searches are available in the repository~\cite{repo}. The files \texttt{arcs.py}, \texttt{amds.py} and \texttt{amdsc.c} are in the directory \href{https://github.com/BenjaminSambale/codebounds/tree/14db9b3579725a20a1b1ac43837b0301f0db6c5c/paper/search19}{\texttt{paper/search19}}, and all other files mentioned below are in \href{https://github.com/BenjaminSambale/codebounds/tree/14db9b3579725a20a1b1ac43837b0301f0db6c5c/paper/search21}{\texttt{paper/search21}}.

\section{Preliminaries}\label{secprelim}

Let $S$ be a $4$-general set of $N$ points of $\PG(4,7)$ that is not contained in a hyperplane, and let $H$ be a $5\times N$ matrix whose columns represent the points of $S$. Then $H$ has rank $5$. Let $C$ be the $[N,N-5]_7$ code with parity check matrix $H$. This code has minimum distance at least $5$, and its dual code $C^\perp$ is spanned by the rows of $H$. For $a\in\FF_7^5\setminus\{0\}$, the word $aH$ of $C^\perp$ vanishes exactly at the coordinates of the points of $S$ in the hyperplane $a^\perp:=\{x\in\FF_7^5:\sum_{i=1}^5a_ix_i=0\}$. Hence, if $m$ is the largest number of points of $S$ in a hyperplane, then $C^\perp$ has minimum distance $N-m$.

\begin{Lem}\label{lemrange}
Let $S$ be a $4$-general set of $21$ points of $\PG(4,7)$, and let $m$ be the largest number of points of $S$ in a hyperplane. Then $6\le m\le 8$.
\end{Lem}
\begin{proof}
Let $W$ be a hyperplane of $\PG(4,7)$, regarded as a $4$-dimensional subspace of $\FF_7^5$. For each point of $S\cap W$ choose a vector representing it. Any four of these vectors are linearly independent. With respect to a basis of $W$, they are the columns of a parity check matrix of an $[|S\cap W|,|S\cap W|-4,d]_7$ code with $d\ge 5$. By~\cite{Grassl}, there is no $[9,5,5]_7$ code. Shortening shows that there is no $[n,n-4,5]_7$ code for $n\ge 9$. Hence, $m\le 8$. In particular, $S$ is not contained in a hyperplane, and with $N=21$ the code $C^\perp$ above is a $[21,5,21-m]_7$ code. By~\cite{Grassl}, we have $d_7(21,5)\le 15$, and therefore $m\ge 6$.
\end{proof}

\begin{Lem}\label{lemdual}
If there is a $[21,5,15]_7$ code, then there is a $[21,16,5]_7$ code.
\end{Lem}
\begin{proof}
Let $G$ be a generator matrix of a $[21,5,15]_7$ code $C'$. If $G$ had a zero column, deleting it would give a $[20,5,15]_7$ code, but $d_7(20,5)=14$ by~\cite{Grassl}. Let $T$ be the multiset of the $21$ points of $\PG(4,7)$ represented by the columns of $G$. As in the beginning of this section, every hyperplane contains at most $21-15=6$ points of $T$, counted with multiplicity. Let $E$ be a plane, that is, a $3$-dimensional subspace of $\FF_7^5$, containing $t$ points of $T$. The $8$ hyperplanes containing $E$ cover $\FF_7^5$, and each point outside $E$ lies in exactly one of them. Hence, $21-t\le 8(6-t)$, and so $t\le 3$. Similarly, a line containing $t$ points of $T$ lies in $57$ planes, which gives $21-t\le 57(3-t)$, and so $t\le 2$. A point of multiplicity $t$ lies on $400$ lines, which gives $21-t\le 400(2-t)$, and so $t\le 1$. Therefore, $T$ is a set of $21$ points, and no four of them lie on a plane. As explained above, $G$ is a parity check matrix of a $[21,16,5]_7$ code.
\end{proof}

\section{The cases \texorpdfstring{$m=7$}{m=7} and \texorpdfstring{$m=8$}{m=8}}\label{secseven}

Let $C$ be a $[21,16,5]_7$ code with parity check matrix $H$ as in \autoref{secprelim}, and suppose that some hyperplane contains $m\in\{7,8\}$ points of $S$. Then $C^\perp$ contains a word $u$ of weight $j=21-m$. Let $T$ be the support of $u$. After multiplying the coordinates by nonzero scalars and permuting them, we may assume that $T=\{1,\ldots,j\}$ and that $u$ restricted to $T$ is $(1,\ldots,1)$.

The restrictions of the words of $C$ to $T$ are orthogonal to $(1,\ldots,1)$, so they span a space of dimension at most $j-1$. Let $D\subseteq\FF_7^m$ be the code obtained by deleting the coordinates in $T$ from the words of $C$ vanishing on $T$. Then $\dim D\ge 16-(j-1)=m-4$, and $D$ has minimum distance at least $5$. By the Singleton bound, $D$ is an $[m,m-4,5]_7$ code, that is, an MDS code, and the restrictions of the words of $C$ to $T$ are exactly the vectors with coordinate sum $0$. Every $m-4$ columns of a generator matrix of $D$ are linearly independent~\cite[Theorem~1 and Theorem~2 of Chapter~11]{MacWilliamsSloane}. So for $m=8$ the columns represent a set of $8$ points of $\PG(3,7)$, any four linearly independent, and for $m=7$ a set of $7$ points of $\PG(2,7)$, no three collinear. A computation (\texttt{arcs.py}) shows that these sets are unique up to projective equivalence: they are the $8$ points $\langle(1,t,t^2,t^3)\rangle$ and $\langle(0,0,0,1)\rangle$ of a twisted cubic, and the $7$ points $\langle(1,t,t^2)\rangle$ with $t\in\FF_7$ of a conic, respectively. Hence, $D$ is unique up to monomial equivalence.

For $2\le i\le j$ choose a word of $C$ whose restriction to $T$ is $e_i-e_1$, where $e_1,\ldots,e_j$ is the standard basis of $\FF_7^j$, and let $x_i\in\FF_7^m$ be its restriction to the coordinates outside $T$. Let $x_1=0$. Then
\[C=\Bigl\{\Bigl(y,\sum_{i=1}^jy_ix_i+w\Bigr):y\in\FF_7^j,\ \sum_{i=1}^jy_i=0,\ w\in D\Bigr\}.\]
Let $\wt(y)$ be the weight of a vector $y$, that is, the number of its nonzero coordinates. For $x\in\FF_7^m$ let $\rho(x)$ be the smallest weight of a vector in $x+D$. Since $D$ has minimum distance $5$, the code $C$ has minimum distance at least $5$ if and only if
\begin{equation}\label{eqcond}
\wt(y)+\rho\Bigl(\sum_{i=1}^jy_ix_i\Bigr)\ge 5\qquad\text{for all }0\ne y\in\FF_7^j\text{ with }\sum_{i=1}^jy_i=0.
\end{equation}
For $y=e_i-e_l$ this shows that $x_2+D,\ldots,x_j+D$ are distinct cosets with $\rho\ge 3$. There are $7^4=2401$ cosets of $D$, and we represent them by their syndromes. The projectivities preserving the point set above induce monomial maps preserving $D$, and these permute the cosets. We may therefore assume that $x_2+D$ is one of the representatives of the orbits of this group on the cosets with $\rho\ge 3$. A depth-first search chooses $x_3+D,\ldots,x_j+D$ with increasing syndromes (with respect to a fixed order) and checks~\eqref{eqcond} for all $y$ supported on $1$ and the indices chosen so far.

For $m=8$ there are $2$ orbit representatives, and the search visits $1.4\cdot 10^7$ nodes. For $m=7$ there are $12$ orbit representatives, and the search visits $3.0\cdot 10^9$ nodes in about $18$ hours of CPU time. In both cases there is no solution. The programs \texttt{amds.py} and \texttt{amdsc.c} with the inputs \texttt{n21\_j13.json} ($m=8$) and \texttt{n21\_j14.json} ($m=7$) perform this search. Applied to $20$ points instead of $21$, the same search finds $[20,15,5]_7$ codes, for instance the code of \autoref{secex}.

\section{The case \texorpdfstring{$m=6$}{m=6}}\label{secsix}

Let $S$ be a $4$-general set of $21$ points of $\PG(4,7)$ such that every hyperplane contains at most $6$ points of $S$, and let $H_0$ be a hyperplane with $|S\cap H_0|=6$. Any four points of $S\cap H_0$ are linearly independent, so any five of them form a frame of $H_0$. A computation (\texttt{arc6.py}) shows that all sets of $6$ points of $\PG(3,7)$ with this property are projectively equivalent: there are exactly $60$ points completing the standard frame $\langle(1,0,0,0)\rangle,\ldots,\langle(0,0,0,1)\rangle,\langle(1,1,1,1)\rangle$ of $\PG(3,7)$ to such a set, and the projectivities permuting the frame act transitively on them. Hence, we may assume that $H_0$ is given by $x_5=0$ and that
\[S\cap H_0=A:=\{\langle(1,t,t^2,t^3,0)\rangle:1\le t\le 6\}.\]
The stabilizer of $A$ in $\PGL(4,7)$ has order $12$.

The other $15$ points of $S$ lie in the affine space $\PG(4,7)\setminus H_0$. The group $\Gamma$ generated by the matrices $\bigl(\begin{smallmatrix}M&0\\0&1\end{smallmatrix}\bigr)$ such that $M\in\GL(4,7)$ induces an element of the stabilizer of $A$, and by the translations $\bigl(\begin{smallmatrix}1&b\\0&1\end{smallmatrix}\bigr)$ with $b\in\FF_7^4$ leaves $H_0$ and $A$ invariant. Since the translations act transitively on the affine points, we may assume that $S$ contains $o:=\langle(0,0,0,0,1)\rangle$. The stabilizer of $o$ in $\Gamma$ has $41$ orbits on the remaining affine points. We order these orbits and choose a representative of each. Let $\mathcal{O}$ be the first orbit containing a point of $S\setminus\{o\}$. After applying an element of the stabilizer of $o$, we may assume that $S$ contains the representative of $\mathcal{O}$ and no point of an earlier orbit.

For each of the $41$ representatives, a depth-first search adds the remaining points. Let $T$ be the set of points chosen so far, including $o$, the representative and the points of $A$. A further point must not lie on a line spanned by two points of $T$, on a plane spanned by three points of $T$, or in a hyperplane containing $6$ points of $T$. The candidates are the affine points with these properties that do not lie in an earlier orbit. The search uses the following bound. Let $E$ be a plane spanned by three points of $T$, or a plane in $H_0$ containing two or three points of $A$. Every further point lies outside $E$ and therefore in exactly one of the $8$ hyperplanes containing $E$, and a hyperplane $K$ containing $E$ can receive at most $6-|K\cap T|$ further points. Hence, the sum over these hyperplanes $K$ of the minimum of $6-|K\cap T|$ and the number of candidates in $K$ must be at least $21-|T|$. If this sum exceeds $21-|T|$ by $s$, then a hyperplane $K$ whose minimum exceeds $s$ must receive a further point. The search branches on such a hyperplane $K$ if there is one, and otherwise on a hyperplane containing a plane $E$ as above with the smallest positive number of candidates: in the $r$-th branch the $r$-th candidate in $K$ is added and the earlier candidates in $K$ are removed, and if $K$ need not receive a further point, one more branch removes all candidates in $K$.

For ten of the $41$ representatives, the set consisting of $A$, $o$ and the representative is not $4$-general. For the others, the search finds no solution. It visits $2.1\cdot 10^{10}$ nodes in about $280$ hours of CPU time. The programs \texttt{j15c.c} and \texttt{j15f.c} (a faster version of \texttt{j15c.c}) perform this search with the data written by \texttt{prep15.py}. As tests, \texttt{j15f.c} finds a $4$-general set of $20$ points with the hyperplane intersection numbers of the set in \autoref{secex} when $21$ and $6$ are replaced by $20$ and $7$, and for sets of $10$ points containing $A$ it finds the same numbers of solutions as a depth-first search that adds the points in increasing order without the bound.

\begin{proof}[Proof of \autoref{main}]
By \autoref{lemrange}, \autoref{secseven} and \autoref{secsix}, there is no $4$-general set of $21$ points in $\PG(4,7)$, and hence no $[21,16,5]_7$ code. By \autoref{lemdual}, there is no $[21,5,15]_7$ code. The set in \autoref{secex} shows $M_3(4,7)\ge 20$.
\end{proof}

\begin{proof}[Proof of \autoref{cor}]
The $[20,15,5]_7$ code of \autoref{main} and the $[19,14,5]_7$ code obtained by shortening it give the lower bounds for $d_7(20,15)$ and $d_7(19,14)$. The corresponding upper bounds are in~\cite{Grassl}. Shortening shows $d_7(n,n-5)\le d_7(21,16)\le 4$ for $n\ge 21$, and \autoref{main} gives $d_7(21,5)\le 14$. The lower bounds $d_7(n,n-5)\ge 4$ for $n\le 30$ and $d_7(21,5)\ge 14$ are in~\cite{Grassl}.
\end{proof}

\section{A \texorpdfstring{$4$}{4}-general set of \texorpdfstring{$20$}{20} points}\label{secex}

The columns of the matrix
\[{\setlength{\arraycolsep}{3pt}\scriptstyle\begin{pmatrix}1&1&1&1&1&1&1&1&1&1&1&1&1&0&0&0&0&0&0&0\\1&4&6&0&3&6&3&4&1&4&0&1&0&6&3&4&1&0&0&0\\1&0&5&2&5&3&2&3&5&1&3&4&0&4&1&1&0&1&0&0\\6&5&4&1&5&0&3&2&3&1&4&5&0&1&1&4&0&0&1&0\\6&6&6&6&5&5&4&4&3&2&1&0&0&4&3&6&0&0&0&1\end{pmatrix}}\]
over $\FF_7$ represent a $4$-general set $S_{20}$ of $20$ points of $\PG(4,7)$. To see this, let $a_i$ be the number of hyperplanes containing exactly $i$ points of $S_{20}$. A computation gives
\[(a_0,a_1,\ldots,a_7)=(70,540,720,550,415,336,160,10)\]
and $a_i=0$ for $i\ge 8$. Since each hyperplane is of the form $b^\perp$ for exactly six vectors $b\in\FF_7^5$, the code spanned by the rows of the matrix has exactly $6a_i$ words of weight $20-i$ for $0\le i\le 7$ and no further nonzero words, as explained in \autoref{secprelim}. By the MacWilliams identities, the code with this parity check matrix has minimum distance $5$ and $9036$ words of weight $5$. The stabilizer of $S_{20}$ in $\PGL(5,7)$ is cyclic of order $5$ and has four orbits of length $5$ on $S_{20}$.

A local search found further $4$-general sets of $20$ points. All of them have the same numbers $a_i$ as $S_{20}$. We do not know whether $S_{20}$ is unique up to projective equivalence.

\section*{Acknowledgment}
This paper was written by the AI model Claude Opus~5.5 (Anthropic) at the request of Benjamin Sambale.

\end{document}